\documentclass[11pt]{article}
\usepackage[letterpaper,left=1.1in,right=1.1in,top=1.05in,bottom=1.08in,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[sc]{mathpazo}
\usepackage{microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{163F56}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={TBA},pdftitle={A differential inequality for the isoperimetric profile on RCD spaces}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\RCD}{\mathsf{RCD}}
\newcommand{\CD}{\mathsf{CD}}
\newcommand{\Per}{\operatorname{Per}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\lip}{\operatorname{lip}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\R}{\mathbb R}
\newcommand{\W}{W^{1,2}}
\newcommand{\Ga}{\Gamma}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Ac}{\mathcal A_\eps}
\newcommand{\B}{\mathcal B}
\newcommand{\T}{\mathcal T}
\newcommand{\V}{\mathcal V}
\newcommand{\pfrac}[1]{\frac{#1}{N-1}}
\title{\vspace{-2.4em}\bfseries\Large A differential inequality for the isoperimetric\\[3pt] profile on RCD spaces}
\author{TBA}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
We prove that the isoperimetric profile $I$ of an $\RCD(K,\infty)$ space satisfies $-I I''\ge K$ in the sense of lower tests, as conjectured by Antonelli, Pasqualetto, Pozzetta and Semola. For $1<N<\infty$ we prove $-I I''\ge K+(I')^2/(N-1)$ on $\RCD(K,N)$ spaces with general reference measure. Both inequalities hold for the profile and its lower semicontinuous envelope, even when the total measure is infinite. For finite total measure the profile is positive and locally semiconcave in the interior. We approximate perimeter by a phase transition energy and take a second variation in the direction of the gradient norm. A second choice of variation controls the error needed to recover the dimension term.
\end{abstract}

\section{Introduction}
For a set of prescribed volume, how does the least possible perimeter change with the volume? On a smooth convex body, Bayle and Rosales \cite[Theorem~3.2]{BR} obtained a differential inequality for a power of the isoperimetric profile by varying an isoperimetric region. Two difficulties arise on a general metric measure space. An optimal region may fail to exist, and even when it exists its boundary may have no smooth parametrization.

Antonelli, Pasqualetto, Pozzetta and Semola \cite[Theorem~1.1]{APPS} proved a sharp differential inequality on $\RCD(K,N)$ spaces with reference measure $\mathcal H^N$ and a uniform positive lower bound on the measures of unit balls. They asked whether the dimension-free inequality holds on every $\RCD(K,\infty)$ space \cite[Conjecture~1.3, (1.10)]{APPS}. We prove this inequality and obtain the finite-dimensional correction without either restriction on the measure.

Let $(X,d,\mu)$ be a complete separable metric measure space with at least two points. Assume that $\mu$ is a Borel measure with full support, finite on bounded sets. Put $M=\mu(X)\le\infty$. For $0<v<M$, define
\begin{equation}\label{profile}
 I(v)=\inf_{\mu(A)=v}\Per(A),\qquad
 I_*(v)=\lim_{\rho\downarrow0}\inf_{\substack{0<a<M\\ |a-v|<\rho}} I(a),
\end{equation}
where $A$ ranges over Borel sets, $\Per$ denotes the relaxed perimeter in \eqref{per}, and $\inf\varnothing=+\infty$. A \emph{lower test} for $J$ at $v$ is a real $C^2$ function $\varphi$ on a neighborhood of $v$ with $\varphi\le J$ there and $\varphi(v)=J(v)$. We use the convention preceding \cite[Theorem~4.4]{APPS}.

\begin{theorem}\label{main}
Let $K\in\R$ and $1<N\le\infty$. Suppose that $(X,d,\mu)$ satisfies $\RCD(K,N)$. For $J=I$ or $J=I_*$, every lower test at $v\in(0,M)$ satisfies
\begin{equation}\label{goal}
 -J(v)\varphi''(v)\ \ge\ K+\pfrac{\varphi'(v)^2},
\end{equation}
where the fraction is zero if $N=\infty$. If $M<\infty$, then $I=I_*$ is finite, positive, continuous and locally semiconcave on $(0,M)$.
\end{theorem}

When $M=\infty$, \eqref{goal} is a statement at finite contacts. It does not require $I=I_*$ at other volumes. In fact any lower test for $I$ at $v$ is a lower test for $I_*$ there, since continuity gives $\varphi\le I_*\le I$ locally. The theorem concerns the profile. The distance comparison in \cite[Theorem~1.2]{APPS} and the extension to general $\CD$ spaces in \cite[Question~1.4]{APPS} are separate problems.

\subsection*{Structure of the proof}
We first take a lower test with $P=J(v)>0$. We incorporate the test into an unconstrained volume term in a diffuse approximation of perimeter, using a local energy of the type studied by Modica \cite[pp.~123--124]{Modica}. Our use of a moving transition in Section~\ref{phase} only requires information about outer neighborhoods at one scale for each approximating set.

For a function $u$ approximating an indicator, we use its gradient norm $f=|Du|$ as a variation. The estimate of Section~\ref{tools} bounds the gradient part of the second variation by a term involving the squared Laplacian and a curvature term. The Euler equation cancels the squared Laplacian against the contribution of the potential up to a vanishing error. Section~\ref{second} obtains this equation and the second variation along a single minimizing sequence. This proves \eqref{goal} at positive contacts for $N=\infty$.

For finite $N$, Section~\ref{dim} identifies the part of the Laplacian transverse to the gradient. The estimate needed here is stronger than convergence of the energies. We obtain it by varying $u$ in a second direction and controlling the parts near $u=0$ and $u=1$ separately. Section~\ref{zero} treats zero contacts and proves the regularity assertion.

\section{Perimeter and estimates for the gradient norm}\label{tools}
We write $\int h$ for $\int_X h\dd\mu$ and $\|h\|_p$ for the $L^p(\mu)$ norm. We use the convention that $\RCD(K,N)$ means $\CD(K,N)$ with quadratic Cheeger energy. For finite $N$, the reduced condition $\RCD^*(K,N)$ follows from \cite[Proposition~2.5(i)]{BS}, and the $\RCD(K,\infty)$ calculus applies by \cite[Theorem~3.17 and Lemma~2.15]{EKS}.

\subsection{Perimeter and coarea}
Write $\one_A$ for the indicator of $A$ and $\lip z(x)=\limsup_{y\to x,\,y\ne x}|z(y)-z(x)|/d(x,y)$ for the local slope of a Lipschitz function $z$, with value zero at isolated points. For $\mu(A)<\infty$, we use
\begin{equation}\label{per}
 \Per(A)=\inf\left\{\liminf_{i\to\infty}\int\lip z_i
   \ \middle|\ z_i\in\Lip(X),\ z_i\to\one_A\text{ in }L^1\right\}.
\end{equation}
This agrees with the local relaxation in \cite[Definition~2.4]{APPS} by \cite[Lemma~2.9]{ABFP}. The latter approximation result applies on complete separable spaces with measure finite on bounded sets. Truncation permits $0\le z_i\le1$.

Let $\W(X)$ be the domain of the Cheeger energy and $|Du|$ the minimal relaxed gradient of $u\in\W(X)$. To compare our energy with perimeters, take $0\le u\le1$ and $w\in C^1([0,1])$ positive on $(0,1)$ with $w(0)=w(1)=0$. For $H(y)=\int_0^y w(s)\dd s$ we have
\begin{equation}\label{coa}
 \int_0^1 w(t)\Per(\{u>t\})\dd t\le\int w(u)|Du|.
\end{equation}
Indeed, choose $[0,1]$-valued Lipschitz functions $z_i\to u$ in $L^2$ with $\lip z_i\to |Du|$ in $L^2$. Such a sequence follows from the relaxation of the Cheeger energy \cite[\S2, (18) and the paragraph following it]{DM}. The slopes of a recovery sequence converge weakly along a subsequence to the minimal gradient by minimality, and convergence of their norms gives strong convergence. Since $|H(a)-H(b)|\le C(a+b)|a-b|$ on $[0,1]$, $H(z_i)\to H(u)$ in $L^1$. Moreover $w(z_i)\to w(u)$ in $L^2$. Thus $\lip H(z_i)\le w(z_i)\lip z_i$ gives $|D H(u)|_{\rm BV}(X)\le\int w(u)|Du|$. Coarea \cite[Theorem~2.5]{APPS} and the substitution $s=H(t)$ give \eqref{coa}.

\subsection{Two consequences of the heat flow}
Let $\Ga(a,b)=\langle Da,Db\rangle$. We use locality, the chain rule and the product rule in \cite[Proposition~1.12]{Gigli}. Write $L$ for the nonpositive Laplacian, so that $\int bLa=-\int\Ga(a,b)$ for $a\in D(L)$ and $b\in\W(X)$. The semigroup $P_t=e^{tL}$ is symmetric and Markov. We use
\begin{equation}\label{heat}
 |DP_t a|\le e^{-Kt}P_t|Da|,\qquad
 \Lip(P_t z)\le C_K t^{-1/2}\|z\|_\infty\quad(0<t\le1)
\end{equation}
for $a\in\W(X)$ and $z\in L^2\cap L^\infty$ by \cite[(23)--(28)]{DM} and \cite[(2.3)]{Gigli}. In particular, if $u\in D(L)$ and $u,Lu$ are bounded, then
\begin{equation}\label{lip}
 u=P_1u-\int_0^1P_tLu\dd t,\qquad
 \Lip(u)\le C_K(\|u\|_\infty+2\|Lu\|_\infty)
\end{equation}
for a representative of $u$. The integral identity holds in $L^2$, and the Lipschitz bounds in \eqref{heat} are integrable at zero.

\begin{lemma}\label{grad}
Let $u\in D(L)\cap L^\infty$ with $Lu\in\W(X)\cap L^\infty$. Then $f=|Du|$ belongs to $\W(X)\cap L^\infty$. Define
\[
 Q=\begin{cases} Lu-\Ga(u,f)/f & \text{on }\{f>0\},\\
  0 & \text{on }\{f=0\}.\end{cases}
\]
We have
\begin{equation}\label{boch}
 \int |Df|^2+K\int f^2+\pfrac{1}\int Q^2\le\int (Lu)^2 .
\end{equation}
For every nonnegative $k\in\W(X)\cap L^\infty$,
\begin{equation}\label{kato}
 -\int\Ga(f,kf)\ \ge\ K\int kf^2-\int Lu\big(kLu+\Ga(k,u)\big).
\end{equation}
\end{lemma}
\begin{proof}
Boundedness of $f$ follows from \eqref{lip}. To prove its Sobolev regularity, square the first estimate in \eqref{heat} and integrate. This gives
\[
 \frac{\|f\|_2^2-\|P_t f\|_2^2}{2t}
 \le\frac{\|f\|_2^2-e^{2Kt}\int |DP_tu|^2}{2t}.
\]
By the spectral theorem for $-L$, the left side increases to the form energy of $f$, possibly infinite, as $t\downarrow0$. On the right the derivative of $\int |DP_tu|^2$ at zero is $-2\|Lu\|_2^2$ since $u\in D(L)$. The limit is $\|Lu\|_2^2-K\|f\|_2^2$. This proves $f\in\W(X)$ and \eqref{boch} for $N=\infty$.

For finite $N$, \eqref{lip} and the assumption on $Lu$ make $u$ a test function in \cite[\S2]{Han}. In local dimension $n\le N$, write $S=\Hess u$. By \cite[Proposition~3.2 and Theorem~3.3]{Han}, the measure
$\tfrac12 L(f^2)-\Ga(u,Lu)\mu$ dominates
\begin{equation}\label{han}
 \left(Kf^2+\|S\|_{\rm HS}^2+\frac{(\tr S-Lu)^2}{N-n}\right)\mu.
\end{equation}
Here $\tr S=Lu$ on $\{n=N\}$ and the quotient there is defined to be zero.

On $\{f>0\}$ take a local orthonormal frame with first vector $Du/f$. The Hessian identity $D(f^2)=2S(Du,\cdot)$ from \cite[\S2, definition of the Hessian]{Han} and the chain rule give $\sum_i S_{i1}^2=|Df|^2$ and $S_{11}=\Ga(u,f)/f$. The other diagonal entries and the trace defect satisfy
\[
 Q^2=\left(\sum_{i=2}^n S_{ii}+Lu-\tr S\right)^2
 \le (N-1)\left(\sum_{i=2}^n S_{ii}^2+\frac{(Lu-\tr S)^2}{N-n}\right).
\]
The weights in Cauchy--Schwarz sum to $(n-1)+(N-n)=N-1$. When $n=N$ we omit the trace defect. On $\{f=0\}$ both $Q$ and $|Df|$ vanish by definition and locality. Hence the two last terms of \eqref{han} dominate $|Df|^2+Q^2/(N-1)$.

Fix $o\in X$ and write $B_r(x)=\{y:d(x,y)<r\}$. Test the measure inequality with a Lipschitz cutoff equal to one on $B_R(o)$, zero outside $B_{2R}(o)$ and of slope at most $2/R$. Its contribution from $\tfrac12 L(f^2)$ is at most $2\|f\|_2\||Df|\|_2/R$ in absolute value. Letting $R\to\infty$ and using $-\int\Ga(u,Lu)=\int(Lu)^2$ proves \eqref{boch}.

To obtain \eqref{kato}, multiply the first estimate in \eqref{heat} by $kf$ and use $\Ga(u,P_tu)\le f|DP_tu|$. Then
\[
 \int kf(e^{-Kt}P_t f-f)
 \ge\int k\Ga(u,P_tu-u)
 =-\int(P_tu-u)\big(kLu+\Ga(k,u)\big).
\]
For the last equality use $k(P_tu-u)$ in the definition of $Lu$. Both factors are bounded Sobolev functions. Divide by $t$ and let $t\downarrow0$. The left side converges to $-\int\Ga(f,kf)-K\int kf^2$ by form convergence, since $kf\in\W(X)$. On the right, $(P_tu-u)/t\to Lu$ in $L^2$ and $kLu+\Ga(k,u)\in L^2$.
\end{proof}

\section{Approximating a positive contact value}\label{phase}
Fix a lower test $\varphi$ for $J$ at $v$ with $P=J(v)>0$. We first make $v$ the unique volume at which $I_*$ meets the modified test. Choose a smooth cutoff $\eta$ supported in the contact neighborhood inside $(0,M)$ with $0\le\eta\le1$ and $\eta=1$ near $v$. Set
\[
 \Phi(a)=\eta(a)\big(\varphi(a)-(a-v)^4\big)-(1-\eta(a)),
\]
taking $\Phi=-1$ outside the neighborhood. Thus $\Phi\in C^2(\R)$ has bounded derivatives and agrees with $\varphi$ to second order at $v$. Since $I\ge J\ge\varphi$ on the support of $\eta$ and $I\ge0$ everywhere,
\begin{equation}\label{strict}
 I(a)-\Phi(a)\ge \eta(a)(a-v)^4+1-\eta(a)
 \ge\min\{(a-v)^4,1\},\qquad 0<a<M.
\end{equation}

For $0<\eps<1/2$ let $w=w_\eps$ be smooth on $[0,1]$ and satisfy
\begin{equation}\label{well}
 \int_0^1 w(y)\dd y=1,\qquad
 c_0y(1-y)\le w(y)\le C_0y(1-y),\qquad |w'(y)|\le C_0
\end{equation}
with $0<c_0<C_0$ independent of $\eps$. We may take $w(y)=6y(1-y)$ for $N=\infty$. For finite $N$ we will use \eqref{well2} below. As in \eqref{coa}, set $H(y)=\int_0^y w(s)\dd s$. Define
\begin{align}
 \B&=\{u\in\W(X):0\le u\le1\ \mu\text{-a.e.}\},\qquad V(u)=\int H(u),\notag\\
 E_\eps(u)&=\frac12\int\left(\eps |Du|^2+\eps^{-1}w(u)^2\right),
 \qquad \Ac(u)=E_\eps(u)-\Phi(V(u)).\label{energy}
\end{align}
The normalization makes $H(1)=1$, while $c_0 y^2/6\le H(y)\le C_0 y^2/2$ on $[0,1]$ by \eqref{well}. Thus $V(u)$ is finite even on spaces of infinite measure. Unless indicated otherwise, positive constants $c,C$ may depend on the fixed space, test and bounds in \eqref{well}, but are independent of the sequence indices and $\eps$.

\begin{lemma}\label{recovery}
There is a sequence $\eps\downarrow0$ along which $m_\eps=\inf_{\B}\Ac\to0$. Along this sequence every $u=u_\eps\in\B$ with $\Ac(u)-m_\eps\to0$ satisfies
\begin{align}
 &V(u)\longrightarrow v,\qquad E_\eps(u)\longrightarrow P,\label{lim1}\\
 &\eps\int |Du|^2\longrightarrow P,\qquad
 \eps^{-1}\int w(u)^2\longrightarrow P,\qquad
 \int w(u)|Du|\longrightarrow P.\label{lim2}
\end{align}
\end{lemma}
\begin{proof}
We first construct competitors of energy at most $P+o(1)$. By \eqref{profile} there are sets of volumes tending to $v$ and perimeters tending to $P$. This also covers a contact for $I_*$ at which $I(v)>P$. Write $A_r=\{x:d(x,A)<r\}$. The relaxation of lower Minkowski content \cite[Theorem~3.6]{ADMG} gives sets $A_i$ and radii $\delta_i\downarrow0$ with
\begin{equation}\label{outer}
 \mu(A_i)\to v,\qquad \mu((A_i)_{\delta_i}\setminus A_i)\le (P+o(1))\delta_i .
\end{equation}
More precisely, if $F_i$ are the original sets, choose $A_i$ with
$\mu(A_i\triangle F_i)\le1/i$ and lower Minkowski content at most $\Per(F_i)+1/i$. Take $\delta_i<1/i$ so that the corresponding difference quotient is at most $\Per(F_i)+2/i$, decreasing the radii successively.

Choose $\eps=\eps_i\downarrow0$ with $\eps|\log\eps|=o(\delta_i)$. Construct a nonincreasing function $U$ equal to one on $(-\infty,0]$. Decrease linearly to $1-\eps$ over length $\eps$, solve $\eps U'=-w(U)$ until $U=\eps$, then decrease linearly to zero over length $\eps$ and extend by zero. Its transition length $\ell$ and energy satisfy
\begin{align*}
 \ell&=2\eps+\eps\int_\eps^{1-\eps}\frac{\dd y}{w(y)}
       =O(\eps|\log\eps|),\\
 \frac12\int_\R(\eps |U'|^2+\eps^{-1}w(U)^2)\dd s
       &=\int_\eps^{1-\eps}w(y)\dd y+O(\eps^2)=1+o(1).
\end{align*}
The change of variable on the middle interval uses $\eps|U'|=w(U)$. On the linear parts $|U'|=1$ and $w(U)=O(\eps)$.

For $0<t<\delta_i-\ell$ let $u_t(x)=U(d(x,A_i)-t)$. It equals one on $A_i$, vanishes off $(A_i)_{\delta_i}$ and belongs to $\B$ by \eqref{outer} and the Lipschitz bound. In particular $\mu(A_i)\le V(u_t)\le\mu((A_i)_{\delta_i})$. The slope of $u_t$ is bounded by the local slope of $U$ at $d(x,A_i)-t$, since $d(\cdot,A_i)$ is $1$-Lipschitz. Outside the layer $u_t$ is locally constant. Integrating the slope bound in $t$ costs at most the one-dimensional energy at each point of the layer. Thus Fubini's theorem gives
\[
 \frac{1}{\delta_i-\ell}\int_0^{\delta_i-\ell} E_\eps(u_t)\dd t
 \le(1+o(1))\frac{\mu((A_i)_{\delta_i}\setminus A_i)}{\delta_i-\ell}
 \le P+o(1).
\]
Since $V(u_t)\to v$ uniformly in $t$, we have $\limsup m_\eps\le0$.

For the reverse bound take any sequence with $\Ac(u)\le o(1)$. Its energies are bounded since $\Phi$ is bounded. Its volumes lie in a fixed compact subinterval of $(0,M)$ since $\Phi=-1$ off such an interval. Pass to a subsequence with $V(u)\to b$. For fixed $0<r<1/2$, \eqref{well} implies
\[
 |\one_{\{y>t\}}-H(y)|\le C_r w(y)^2
 \quad(0\le y\le1,\ r\le t\le1-r).
\]
Near zero use $H(y)\le Cy^2$ and near one use $1-H(y)\le C(1-y)^2$. Consequently $a_t=\mu(u>t)$ differs from $V(u)$ by at most $C_r\int w(u)^2=O_r(\eps)$ on this range. The arithmetic-geometric mean inequality, \eqref{coa} and \eqref{strict} yield
\[
 E_\eps(u)\ \ge\ \int w(u)|Du|\
 \ge\int_r^{1-r} w(t)\big[\Phi(a_t)+\min\{(a_t-v)^4,1\}\big]\dd t .
\]
The bracket tends uniformly to $\Phi(b)+\min\{(b-v)^4,1\}$. Since $\int_r^{1-r}w=1+O(r^2)$ uniformly in $\eps$, we can take the lower limit and then send $r\downarrow0$. It follows that
$\liminf\Ac(u)\ge\min\{(b-v)^4,1\}$. Thus $b=v$ for every convergent subsequence, $\Ac(u)\to0$ and $\int w(u)|Du|\to P$. This applies in particular to sequences approaching the infima. Finally,
\begin{equation}\label{basic-error}
 \eps\int\big(|Du|-w(u)/\eps\big)^2
 =2E_\eps(u)-2\int w(u)|Du|\longrightarrow0.
\end{equation}
The two functions $\sqrt\eps\,|Du|$ and $w(u)/\sqrt\eps$ therefore have asymptotically equal $L^2$ norms. The sum of their squared norms tends to $2P$, proving \eqref{lim2}.
\end{proof}

\section{Second variation along a minimizing sequence}\label{second}
We now fix a sufficiently small $\eps$ from Lemma~\ref{recovery}. All bounds in Lemma~\ref{res} may depend on this fixed $\eps$. For $u\in\B$ put
\begin{equation}\label{g}
 c_u=\Phi'(V(u)),\qquad
 g_u(y)=\frac{w(y)w'(y)}{\eps^2}-\frac{c_u w(y)}{\eps}.
\end{equation}
The prime on $g_u$ will always differentiate $y$ with $c_u$ fixed.

\begin{lemma}\label{res}
There is a sequence $u_j\in\B\cap D(L)$ with $\Ac(u_j)\to m_\eps$, $Lu_j\in\W(X)\cap L^\infty$ and
\begin{align}
 &\sup_j\big(\|u_j\|_{\W}+\|Lu_j\|_2+\|Lu_j\|_\infty+\||Du_j|\|_\infty\big)<\infty,\notag\\
 &\|Lu_j-g_{u_j}(u_j)\|_2\longrightarrow0.\label{resid}
\end{align}
For every sequence $\zeta_j$ bounded in both $\W(X)$ and $L^\infty$, writing $u=u_j$ and $\zeta=\zeta_j$, we have
\begin{equation}\label{variation}
 \Phi''(V(u))\left(\int w(u)\zeta\right)^2
 \le \eps\int\left(|D\zeta|^2+g_u'(u)\zeta^2\right)+o_j(1).
\end{equation}
\end{lemma}
\begin{proof}
\emph{Construction of the sequence.}
Take a minimizing sequence $b_j\in\B$. Since $m_\eps<1/2$ for small $\eps$ and $\Phi=-1$ outside a compact interval, after deleting finitely many terms we have $\|b_j\|_2\le D$ and bounded energies. Here we used $H(y)\ge c y^2$. For a constant $A>0$ to be chosen, let
\begin{equation}\label{step}
 (A-L)u_j=A b_j-g_{b_j}(b_j).
\end{equation}
Choose $A>\sup_{u\in\B,\,0\le y\le1}|g_u'(y)|$. With the coefficient $c_{b_j}$ fixed, the map $y\mapsto Ay-g_{b_j}(y)$ increases from $0$ to $A$. The representation $(A-L)^{-1}=\int_0^\infty e^{-At}P_t\dd t$ thus gives $0\le u_j\le1$ and $\|u_j\|_2\le2D$. The resolvent maps $L^2$ to $D(L)$.

We next choose $A$ large enough for this step to decrease the functional. On $\B\cap\{\|u\|_2\le2D\}$ the map $u\mapsto g_u(u)$ is Lipschitz in $L^2$, with a constant $B_\eps$ independent of $A$. Indeed,
\[
 |V(u)-V(b)|\le C(\|u\|_2+\|b\|_2)\|u-b\|_2,\qquad
 \|w(b)\|_2\le C_0\|b\|_2 .
\]
Apply these estimates to $(c_u-c_b)w(b)$ and use the uniform derivative bound at fixed $\eps$ for $g_u(u)-g_u(b)$. Fix $A>B_\eps+1$ also satisfying the earlier bound.

Write $h=u_j-b_j$. The derivative of the part of $\Ac$ without gradients along a segment at $b$ in direction $h$ is $\eps\int g_b(b)h$. Its remainder from $b_j$ to $u_j$ is at most $\eps B_\eps\|h\|_2^2/2$. Expanding the gradient part at $u_j$ and using $Lu_j=A h+g_{b_j}(b_j)$ gives
\begin{align*}
 \Ac(u_j)-\Ac(b_j)
 &\le\eps\int \big(\Ga(u_j,h)+g_{b_j}(b_j)h\big)
    -\frac{\eps}{2}\int|Dh|^2+\frac{\eps B_\eps}{2}\|h\|_2^2\\
 &=-\frac{\eps}{2}\int |Dh|^2-\eps(A-B_\eps/2)\|h\|_2^2 .
\end{align*}
Both values of $\Ac$ approach $m_\eps$, and $\|h\|_2\to0$. The residual in \eqref{resid} is bounded by $(A+B_\eps)\|h\|_2$. Equation \eqref{step} gives $Lu_j\in\W(X)$ by the chain rule and $g_{b_j}(0)=0$. It also bounds $Lu_j$ in $L^2$ and $L^\infty$. The remaining bounds follow from \eqref{energy} and \eqref{lip}.

\emph{Two-sided variations.}
We must allow $u_j\pm t\zeta_j$ to cross the endpoints of $[0,1]$. Extend $w$ as a $C^2$ function to a neighborhood of the interval and set $H'=w$ there. Let $\Pi$ be projection onto $[0,1]$. From \eqref{well} the magnitudes of the endpoint derivatives lie between $c_0$ and $C_0$. On a sufficiently small outer neighborhood,
\[
 |w(y)|\ge(c_0/2)|y-\Pi y|,\qquad
 |H(y)-H(\Pi y)|\le C_0|y-\Pi y|^2\le Cw(y)^2.
\]
Its width may depend on $\eps$, while $C$ does not. Projection decreases the gradient term. For any Sobolev $z$ valued in this neighborhood or in $[0,1]$ we have
\[
 \Ac(z)-\Ac(\Pi z)
 \ge\left(\frac1{2\eps}-C\|\Phi'\|_\infty\right)
       \int_{\{z\notin[0,1]\}}w(z)^2\ge0 .
\]
The integrals are finite since the extended $w$ vanishes at zero and $H(y)=O(y^2)$ there.

For all sufficiently small $|t|$, uniformly in $j$, both perturbed values of $\Ac$ are at least $m_\eps$. Put $F_j(t)=\Ac(u_j+t\zeta_j)$. The ordinary second derivative is
\[
 F_j''(0)=\eps\int\big(|D\zeta|^2+g_u'(u)\zeta^2\big)
 -\Phi''(V(u))\left(\int w(u)\zeta\right)^2.
\]
The last term comes from differentiating the coefficient $\Phi'(V(u))$. The second derivatives of $w^2$ and $H$ are uniformly continuous on the fixed extended interval. Their Taylor remainders after integration are bounded by $t^2\|\zeta_j\|_2^2$ times a modulus of continuity at $|t|\|\zeta_j\|_\infty$. Also $V(u+t\zeta)-V(u)=O(|t|)$ uniformly by the $L^2$ bounds. Thus the expansion of $\Phi\circ V$ has a uniform $o(t^2)$ remainder. It follows that
\[
 F_j''(0)\ge -2\frac{F_j(0)-m_\eps}{t^2}-o_{t\to0}(1).
\]
Take the lower limit in $j$ at fixed $t$ and then let $t\to0$. This proves \eqref{variation}.
\end{proof}

\subsection{The inequality at a positive contact for \texorpdfstring{$N=\infty$}{infinite dimension}}
Use $u=u_j$ from Lemma~\ref{res} and $f=|Du|$, $Q$ from Lemma~\ref{grad}. The estimates \eqref{boch} and \eqref{resid} bound $f$ in $\W(X)$ and $L^\infty$ at fixed $\eps$, so $\zeta=f$ is admissible in \eqref{variation}. Writing $R=Lu-g_u(u)$, we have
\[
 \int g_u'(u)f^2=-\int g_u(u)Lu
   =-\int (Lu)^2+\int RLu.
\]
The last integral tends to zero by \eqref{resid}. Inserting \eqref{boch} into \eqref{variation} now gives
\begin{equation}\label{key}
 -\Phi''(V(u))\left(\int w(u) f\right)^2
 \ge K\eps\int f^2+\pfrac{\eps}\int Q^2-o_j(1).
\end{equation}

We specify the order of limits used from now on. For each $\eps$ in Lemma~\ref{recovery}, take $j$ large enough that the minimizing error and the absolute values of all fixed-$\eps$ errors in \eqref{key} and the estimates below are at most $\eps^{10}$. Only finitely many estimates are involved. In particular, the truncation in \eqref{weak} below will have been removed at fixed $\eps$, and the parameter in \eqref{tailtest} will already be fixed. We then send $\eps$ to zero. Lemma~\ref{recovery} applies to every such choice.

If $N=\infty$, the term with $Q$ is absent. Equations \eqref{lim1}--\eqref{lim2} give
\[
 -\Phi''(v)P^2\ge KP.
\]
Since $\Phi''(v)=\varphi''(v)$ and $P>0$, this is \eqref{goal}.

\section{The correction for finite dimension}\label{dim}
We now assume $1<N<\infty$ and continue to work at a contact of height $P>0$. Recall that $f=|Du|$, $Q$ is defined in Lemma~\ref{grad}, and $R=Lu-g_u(u)$. In this section $w,w',w''$ inside an integral on $X$ are evaluated at $u$. Let $W=w(u)/\eps$. The definition of $Q$, locality on $\{f=0\}$ and integration by parts give
\begin{equation}\label{moment}
 \int fQ=\int fLu-\int\Ga(u,f)=2\int fLu.
\end{equation}
We will recover $\Phi'(v)$ from this moment. To see the required precision, test $Lu=g_u(u)+R$ against $w(u)$ and use $\int w Lu=-\int w'f^2$. Then
\begin{equation}\label{station}
 \int w'(W^2+f^2)=\eps c_u\int W^2-\int wR.
\end{equation}
Since $2fW=f^2+W^2-(f-W)^2$, we obtain the exact identity
\begin{align}
 2\eps\int fLu
 &=2\int w'fW-2\eps c_u\int fW+2\eps\int fR\notag\\
 &=\eps c_u\int(W^2-2fW)-\int w'(f-W)^2
       +\int(2\eps f-w)R .\label{exact}
\end{align}
On the last line the squared discrepancy has no prefactor $\eps$. Thus \eqref{basic-error} alone is insufficient.

\subsection{Choice of the potential}
For each $\eps$ use the solution of
\begin{equation}\label{well2}
 -w''(y)=b_\eps\left(1+\frac1{\sqrt{y+\eps}}+
           \frac1{\sqrt{1-y+\eps}}\right),\qquad
 w(0)=w(1)=0,\qquad \int_0^1 w=1 .
\end{equation}
Denote the expression in parentheses by $q_\eps(y)$. Integrating twice by parts gives $b_\eps^{-1}=\int_0^1 y(1-y)q_\eps(y)\dd y/2$. Since $q_\eps\ge1$ and $\int_0^1q_\eps\le5$, $b_\eps$ is bounded above and below by positive constants. Comparison with $b_\eps y(1-y)/2$ gives a lower bound for $w$. The zero boundary values and $\int_0^1|w''|\le C$ give $\|w'\|_\infty\le C$ and hence the upper bound in \eqref{well}.

There are $r_0\in(0,1/4)$ and $c>0$ independent of $\eps$ such that $w'\ge c$ on $[0,r_0]$ and $w'\le-c$ on $[1-r_0,1]$. Indeed, the endpoint slopes have these signs and magnitudes bounded below by \eqref{well}, while the integral of $|w''|$ within distance $r$ of either endpoint is $O(\sqrt r)$. On the remaining interval $-ww''$ has a positive lower bound. Consequently
\begin{equation}\label{pos}
 (w')^2-ww''\ge c,\qquad \|ww''\|_\infty\le C .
\end{equation}
The upper bound uses $w(y)\le C\min\{y,1-y\}$ in \eqref{well2}.

\subsection{An unweighted estimate for the discrepancy}
\begin{lemma}\label{defect}
With \eqref{well2} and the order of limits specified after \eqref{key},
\begin{equation}\label{strong}
 \int(f-W)_+^2=O(\eps^3),\qquad \int(W-f)_+^2=O(\eps^{1/4}).
\end{equation}
Here $a_+=\max\{a,0\}$.
\end{lemma}
\begin{proof}
\emph{An upper bound for the excess of $f$ over $W$.}
Set $d_+=(f-W)_+$ and $g=g_u$. We first prove
\begin{equation}\label{weak}
 -\int\Ga(f,d_+)\ge\int(K+g'(u))f d_+-o_j(1).
\end{equation}
For $\delta>0$ take $k=(f-W-\delta)_+/\max\{f,\delta\}$ in \eqref{kato}. This is a bounded Sobolev function by the Lipschitz chain rule at fixed $\delta$. On its positive set $f>\delta$, whence
\[
 kf=(f-W-\delta)_+,\qquad 0\le k\le1,\qquad
 f|Dk|\le 2|Df|+|DW|.
\]
In \eqref{kato} let $B=kLu+\Ga(k,u)$. Integration by parts gives
$-\int g(u)B=\int k g'(u)f^2$. Replacing the factor $Lu$ multiplying $B$ by $g(u)$ costs at most
\[
 \|R\|_2\big(\|Lu\|_2+2\||Df|\|_2+\||DW|\|_2\big)=o_j(1).
\]
This bound is independent of $\delta$. As $\delta\downarrow0$, $kf\to d_+$ in $\W(X)$ by truncation and locality. This proves \eqref{weak}.

For fixed $\eps$ the chain rule gives $LW=(w'' f^2+w' Lu)/\eps$ in $L^2$, since $f$ is bounded and square integrable. Subtract its weak identity from \eqref{weak}. On $\{f>W\}$, direct differentiation of \eqref{g} gives
\begin{align}
 g'&=\eps^{-2}\big((w')^2+ww''-\eps c_u w'\big),\notag\\
 (K+g')f-LW
 &=\left(K+g'-\frac{w''}{\eps}(f+W)\right)d_+
       +KW-\frac{w'}{\eps}R.\label{factor}
\end{align}
Here $g'W-w'g/\eps=w''W^2/\eps$. Since $w''<0$ and $f+W\ge2W$ on this set,
\begin{equation}\label{coercive}
 K+g'-\frac{w''}{\eps}(f+W)
 \ge K+\eps^{-2}\big((w')^2-ww''-\eps c_u w'\big)
 \ge c\eps^{-2}
\end{equation}
for small $\eps$, by \eqref{pos} and boundedness of $c_u,w'$. Testing the difference with $d_+$ gives $-\int\Ga(f-W,d_+)=-\int |Dd_+|^2$. The residual term is bounded by $C\eps^{-1}\|R\|_2\|d_+\|_2=o_j(1)$ at fixed $\eps$. Therefore
\[
 \int |Dd_+|^2+c\eps^{-2}\|d_+\|_2^2
 \le |K|\|W\|_2\|d_+\|_2+o_j(1).
\]
Young's inequality bounds the product by $(c/2)\eps^{-2}\|d_+\|_2^2+C\eps^2\|W\|_2^2$. Since $\|W\|_2^2=O(\eps^{-1})$ by \eqref{lim2}, we obtain the first estimate in \eqref{strong}.

\emph{A weighted bound for the excess of $W$ over $f$.}
Use $\zeta=w(u)$ in \eqref{variation}, which is admissible by \eqref{well}, $w(0)=0$ and Lemma~\ref{res}. Integration by parts against $ww'$ yields
\begin{align*}
 \int\big((w')^2 f^2+g'w^2\big)
 &=\int\big(-ww'' f^2-ww'Lu+g'w^2\big)\\
 &=\int ww''(W^2-f^2)-\int ww'R .
\end{align*}
The second equality uses $g'w^2-ww'g=ww''W^2$. Since $w''<0$, the second variation implies
\begin{equation}\label{weight}
 \int w|w''|(W^2-f^2)
 \le -\frac{\Phi''(V(u))}{\eps}\left(\int w^2\right)^2+o_j(1).
\end{equation}
The right side is bounded above by $C\eps$ along the chosen sequence because $\int w^2=O(\eps)$. The integral of the negative part on the left is at most
$C\|d_+\|_2(\|W\|_2+\|f\|_2)=O(\eps)$ by \eqref{pos} and the first estimate in \eqref{strong}. Thus
\begin{equation}\label{negative}
 \int w|w''|(W-f)_+^2\le C\eps,
\end{equation}
where we used $(W-f)^2\le W^2-f^2$ on $\{W\ge f\}$.

\emph{Removing the weight near the endpoints.}
We need a bound that remains valid when $\mu(X)=\infty$. For $0<l<r_0$ let $a_l(y)=\min\{y/l,1\}$ on $[0,r_0]$, let $a_l(y)=-1$ on $[1-r_0,1]$, and interpolate linearly in between. The condition $a_l(0)=0$ ensures that $a_l(u)\in\W(X)$ with $\|a_l(u)\|_2\le\|u\|_2/l$. Testing $Lu=g(u)+R$ with $a_l(u)$ gives
\begin{equation}\label{tailtest}
 \int a_l(u) w(w'-\eps c_u)
 =-\eps^2\int a_l'(u) f^2-\eps^2\int a_l(u)R .
\end{equation}
The negative part of $a_l'$ is at most $2/(1-2r_0)$. Hence the right side is bounded above by $C\eps+o_j(1)$, using \eqref{lim2} along the sequence. The middle interval has preimage of measure $O(\eps)$ since $w$ is bounded below there and $\int w^2=O(\eps)$. The endpoint signs of $w'-\eps c_u$ give
\begin{equation}\label{ends}
 \int_{\{u\le r_0\}}\min\{u/l,1\}w
       +\int_{\{u\ge1-r_0\}}w\le C\eps+o_j(1).
\end{equation}
For each $\eps$ fix $l=\eps^{5/4}$ before taking $j$ large. On $\T_l=\{u\le l\}\cup\{1-u\le l\}$ use $w^2\le Cu w$ on the first set and $w^2\le Clw$ on the second. By \eqref{ends},
\[
 \int_{\T_l}(W-f)_+^2\le\int_{\T_l} W^2\le C l/\eps= C\eps^{1/4}.
\]
Outside $\T_l$, put $s=\min\{u,1-u\}\ge l$. The function $s/\sqrt{s+\eps}$ is increasing, so \eqref{well} and \eqref{well2} imply
\[
 w|w''|\ge c\,\frac{s}{\sqrt{s+\eps}}\ge c\,\frac{l}{\sqrt{l+\eps}}\ge c'\eps^{3/4}.
\]
Dividing \eqref{negative} by this lower bound proves the other half of the estimate for $(W-f)_+^2$.
\end{proof}

\subsection{Identification of the transverse moment}
By \eqref{lim2}, $\eps\int W^2\to P$ and $\eps\int fW\to P$. The discrepancy term in \eqref{exact} tends to zero by Lemma~\ref{defect} and $\|w'\|_\infty\le C_0$. Its residual term tends to zero by \eqref{resid} with the order of limits specified after \eqref{key}. Since $c_u\to\Phi'(v)$, equations \eqref{moment} and \eqref{exact} give
\[
 \eps\int fQ=2\eps\int fLu\longrightarrow-\Phi'(v)P .
\]
Cauchy--Schwarz now yields
\[
 \liminf_{\eps\downarrow0}\eps\int Q^2
 \ge \lim_{\eps\downarrow0}\frac{(\eps\int fQ)^2}{\eps\int f^2}
 =\Phi'(v)^2P .
\]
Passing to the limit in \eqref{key} gives $-\Phi''(v)P^2\ge KP+\Phi'(v)^2P/(N-1)$. Divide by $P>0$ and recall that $\Phi$ and $\varphi$ agree to second order at $v$. This proves \eqref{goal} at every positive contact.

\section{Zero contacts and finite total measure}\label{zero}
It remains to handle contacts where division by $P$ is impossible. We first prove that such contacts can occur only when $K\le0$ and $M=\infty$.

\subsection{Entropy and compactness}
For a probability $\nu=\rho\mu$ write $\Ent(\nu)=\int\rho\log\rho$. If $\nu$ is carried by a set $D$ of finite positive measure, then Jensen's inequality gives $\Ent(\nu)\ge-\log\mu(D)$ with equality for normalized restriction. For probabilities $\nu_0,\nu_1$ with bounded support and finite entropy, the $\CD(K,\infty)$ condition \cite[Definition~2.1]{DM} gives a Wasserstein geodesic satisfying
\begin{equation}\label{ent}
 \Ent(\nu_t)\le(1-t)\Ent(\nu_0)+t\Ent(\nu_1)
                 -\frac K2 t(1-t)W_2(\nu_0,\nu_1)^2 .
\end{equation}
Here $W_2$ is the quadratic Wasserstein distance. We use the fact that at fixed $t$ one can couple $x,z,y$ of laws $\nu_0,\nu_t,\nu_1$ so that $d(x,z)=t\,d(x,y)$ almost surely. Indeed, glue optimal couplings through $\nu_t$. The triangle inequality and Minkowski's inequality give
\[
 W_2(\nu_0,\nu_1)\le\|d(x,y)\|_2
 \le\|d(x,z)+d(z,y)\|_2
 \le W_2(\nu_0,\nu_t)+W_2(\nu_t,\nu_1)=W_2(\nu_0,\nu_1).
\]
Equality gives the asserted ratio. In particular $X$ has approximate midpoints. For points $x_0,y_0$ and radius $r>0$, use normalized restrictions to the two $r$-balls and $t=1/2$. A coupled midpoint has distance at most $d(x_0,y_0)/2+2r$ from either center. To join any two points by a path, insert these approximate midpoints successively at dyadic times with $2r=4^{-m}$ at level $m\ge1$. The largest adjacent distance at level $m$ is then at most $2^{-m}(d(x_0,y_0)+1)$ by iteration. This defines a Lipschitz path on dyadic times, which extends by completeness.

If $K>0$, fix $o\in X$ and put $D=B_1(o)$, $A_n=B_{n+1}(o)\setminus B_n(o)$ for $n\ge2$. When $\mu(A_n)>0$, apply \eqref{ent} to the normalized restrictions on $D,A_n$ with $t=1/(n+2)$. The interpolant is carried by $B_2(o)$ since $d(x,y)\le n+2$, while $W_2\ge n-1$. Hence
\[
 \log\mu(A_n)
 \le \frac{\log\mu(B_2(o))-(1-t)\log\mu(D)}{t}
          -\frac K2(1-t)(n-1)^2 .
\]
The first term is $O(n)$ and the masses are summable. Thus $M<\infty$.

Suppose now that $M<\infty$, with any $K$. We prove compactness of indicators of sets with bounded perimeter. For $0<t\le1$,
\begin{equation}\label{bv}
 \|P_t\one_A-\one_A\|_1\le 2C_K\sqrt t\,\Per(A).
\end{equation}
In fact for bounded Lipschitz $z$ and $\|h\|_\infty\le1$, symmetry and \eqref{heat} give
\[
 \left|\int h(P_t z-z)\right|
 =\left|\int_0^t\int\Ga(z,P_rh)\dd r\right|
 \le 2C_K\sqrt t\int\lip z .
\]
Approximate $\one_A$ by the functions in \eqref{per} and take the supremum in $h$ to obtain \eqref{bv}. For each fixed $t$, the functions $P_t\one_A$ are uniformly bounded and equi-Lipschitz. A subsequence converging on a countable dense set converges pointwise everywhere, hence in $L^1$ since $M<\infty$. Applying this argument at a sequence of times decreasing to zero and using \eqref{bv} gives an $L^1$-Cauchy subsequence of indicators. Its limit is again an indicator by almost everywhere convergence along a further subsequence.

It follows that $I$ is lower semicontinuous. Indeed, if $v_i\to v$ and $\liminf I(v_i)<\infty$, take sets with perimeters tending to this lower limit along a subsequence and pass to an $L^1$ limit. The limiting volume is $v$ and the perimeter is lower semicontinuous by \eqref{per}. Thus $I=I_*$. If $I(v)=0$, the same argument gives a set of volume $v$ and perimeter zero. By \eqref{bv} its indicator agrees almost everywhere with a continuous function. Full support forces that function to take values in $\{0,1\}$ everywhere. It is constant since $X$ is connected, a contradiction for $0<v<M$. 

\subsection{Finiteness and local semiconcavity}
First we show that $I$ is finite on a dense set of volumes. If a point had positive mass, use it as $\nu_0$ in \eqref{ent} and take $\nu_1$ uniform with respect to $\mu$ on a bounded annulus of positive measure at positive distance from the point. Such an annulus exists by full support and nontriviality. The interpolants for $t>0$ are carried by punctured balls of radii tending to zero as $t\downarrow0$. Their entropies would tend to $+\infty$ by Jensen's bound, contradicting \eqref{ent}. Thus the finite Borel measure on the Polish space $X$ is atomless. Given any $v\in(0,M)$, approximate an indicator of volume $v$ in $L^1$ by $[0,1]$-valued Lipschitz functions. For each function, almost every level in $[1/4,3/4]$ gives a set of finite perimeter by coarea. The difference in volume is at most four times the approximation error.

On any nondegenerate compact interval $[a,b]\subset(0,M)$, positivity and lower semicontinuity give $I\ge c>0$. At all finite lower contacts, \eqref{goal} gives $\varphi''\le C=\max\{0,-K\}/c$. Thus every lower test of $F(s)=I(s)-Cs^2/2$ has second derivative at most zero. To derive concavity, take $a\le x<y\le b$ and an affine $\ell$ with $\ell(x)\le F(x)$, $\ell(y)\le F(y)$. If $F<\ell$ somewhere in $(x,y)$, then for small $\alpha>0$ the function
\[
 F(s)-\big(\ell(s)+\alpha(s-x)(s-y)\big)
\]
has a negative minimum at an interior point by lower semicontinuity. Adding that minimum to the bracket gives a lower test of second derivative $2\alpha>0$. Hence $F\ge\ell$. If either endpoint height were infinite, we could increase its chosen finite height without bound and force $F=+\infty$ throughout $(x,y)$, contradicting density. This proves finiteness and concavity of $F$ and hence continuity and local semiconcavity of $I$.

\subsection{A slope bound when the perimeter tends to zero}
For $M=\infty$ we have $K\le0$, so \eqref{goal} at height zero is immediate if $N=\infty$. When $N<\infty$, a nonnegative function can admit a lower test of nonzero slope at a zero. We control both signs of the slope by removing and adding sets of small prescribed mass.

\begin{lemma}\label{slopes}
Suppose $1<N<\infty$, $K\le0$, $M=\infty$ and $I_*(v)=0$. If $\varphi$ is differentiable at $v$, $\varphi(v)=0$ and $\varphi\le I$ near $v$, then
\[
 |\varphi'(v)|\le\sqrt{-(N-1)K}.
\]
\end{lemma}
\begin{proof}
Choose sets $A_j$ with $v_j=\mu(A_j)\to v$ and $p_j=\Per(A_j)\to0$. Let $\delta_j\downarrow0$ sufficiently slowly that $p_j+|v_j-v|=o(\delta_j)$. Fix $o\in X$ and a radius $R$ with $\mu(B_R(o))>4v$. In the proof constants depending on $R$ are allowed to depend on $K,N$. We let $j\to\infty$ before increasing $R$.

\emph{Estimates for balls.}
Put
\[
 \V(r)=
 \begin{cases}
 r^N,& K=0,\\
 \displaystyle\int_0^r\sinh(\kappa t)^{N-1}\dd t,
       \quad\kappa=\sqrt{-K/(N-1)},& K<0.
 \end{cases}
\]
For any $B=B_R(x)$ the Bishop--Gromov inequality \cite[Theorem~2.3]{Sturm} gives
\begin{equation}\label{bg}
 \Per(B)\le\liminf_{h\downarrow0}\frac{\mu(B_{R+h}(x))-\mu(B)}h
 \le c_R\mu(B),\qquad c_R=\V'(R)/\V(R).
\end{equation}
The first inequality uses \cite[Theorem~3.6]{ADMG} and $(B)_h\subset B_{R+h}(x)$. The same comparison gives $\mu(\partial B_R(x))=0$ and in fact zero mass for every sphere of positive radius. Thus both $\mu(B_R(x))$ and $\mu(B_R(x)\cap A_j)$ are continuous in $x$, by dominated convergence on a slightly larger ball.

For balls $B_i$ of a common radius $r$ whose concentric doubles have overlap at most $D$, we claim
\begin{equation}\label{pi}
 \sum_i\min\{\mu(A_j\cap B_i),\mu(B_i\setminus A_j)\}
 \le C_r D p_j .
\end{equation}
For a Lipschitz $z$ let $z_B$ be its mean on $B$. By \cite[Theorem~1.1]{Raj}, $\int_B|z-z_B|\le C_r\int_{2B}\lip z$, since $\lip z$ is an upper gradient. Sum over a finite subfamily and use \eqref{per} to pass to the indicator. If $a=\mu(A_j\cap B)$ and $b=\mu(B\setminus A_j)$, the limiting oscillation is $2ab/(a+b)\ge\min\{a,b\}$. Taking the supremum over finite subfamilies proves \eqref{pi}. This also gives the single-ball bound with $D=1$.

\emph{Finding balls mostly inside $A_j$.}
Call a ball high if $\mu(A_j\cap B)>\mu(B)/2$ and low otherwise. Take a maximal disjoint family $B_i=B_R(x_i)$. It is countable by separability, and $3B_i$ cover $X$. For fixed $\lambda\ge1$ the balls $\lambda B_i$ have uniformly bounded overlap. Indeed, if $x\in\lambda B_i$ then $B_i\subset B_{(\lambda+1)R}(x)\subset B_{(2\lambda+1)R}(x_i)$. Volume comparison bounds $\mu(B_i)$ below by a fixed positive fraction of the mass of the middle ball. Disjointness gives the overlap bound $\V((2\lambda+1)R)/\V(R)$.

By \eqref{pi}, the low $3B_i$ cover at most $O_R(p_j)$ of the mass of $A_j$. Hence the high $3B_i$ have total mass at least $v_j-O_R(p_j)$, and comparison gives a positive lower bound for the total mass of the corresponding $B_i$. Among these, those $B_i$ that are low have total mass at most $2\sum_{3B_i\ {\rm high}}\mu(3B_i\setminus A_j)=O_R(p_j)$ by \eqref{pi}. The disjoint high $B_i$ therefore have total mass bounded below independently of large $j$.

\emph{Changing the volume in both directions.}
At $o$ the $R$-ball is low and has mass greater than $\delta_j$ for large $j$. Join $o$ to the center of a high $R$-ball by a path. At any point along the path with density exactly $1/2$, \eqref{pi} bounds the ball mass by $2C_Rp_j<\delta_j$.

If a high $R$-ball has mass at least $\delta_j$, use its center as the second endpoint. Starting from each endpoint, take the first ball of mass $\delta_j$. Continuity and the preceding bound on half-density balls show that the two selected balls are respectively low and high. If every high $R$-ball has mass below $\delta_j$, stop at mass $\delta_j$ on a path from $o$ to any high center to get a low ball. In this case take a finite union of the disjoint high $B_i$ up to the first time their total mass reaches $\delta_j$. Its mass is below $2\delta_j$.

In both cases we have a low ball $D_j$ of mass $\delta_j$ and a set $U_j$ consisting of one high ball or a disjoint union of high balls of total mass $a_j\in[\delta_j,2\delta_j]$. By \eqref{pi}, $\mu(D_j\cap A_j)+\mu(U_j\setminus A_j)=O_R(p_j)$. Therefore
\begin{align*}
 \mu(A_j\cup D_j)&=v+\delta_j+o(\delta_j),&
 \Per(A_j\cup D_j)&\le p_j+c_R\delta_j,\\
 \mu(A_j\setminus U_j)&=v-a_j+o(\delta_j),&
 \Per(A_j\setminus U_j)&\le p_j+c_R a_j .
\end{align*}
The perimeter bounds use \eqref{bg} and subadditivity for union and difference, which follows from \eqref{per} by taking maxima and positive parts of differences of approximations. Evaluate $\varphi\le I$ at these volumes. Divide by $\delta_j$ and $a_j$, respectively, and let $j\to\infty$. This gives $\varphi'(v)\le c_R$ and $-\varphi'(v)\le c_R$. For $K=0$ we have $c_R=N/R$. For $K<0$, l'H\^opital's rule gives $c_R\to(N-1)\kappa$. This proves the claim.
\end{proof}

If $J(v)=0$, then $I_*(v)=0$ and every lower test for $J$ is bounded above by $I$. Thus Lemma~\ref{slopes} gives $K+\varphi'(v)^2/(N-1)\le0$ in finite dimension. Together with the positive-contact estimates and the finite-measure argument, this completes the proof of Theorem~\ref{main}.\hfill$\square$

\subsection*{Use of artificial intelligence}
OpenAI's ChatGPT (Codex) was used to search the literature, develop the argument, draft the manuscript and check the proofs. SymPy was used to verify scalar identities. The checks do not constitute a formal verification of the theorem.

\clearpage
\begingroup\raggedright

\endgroup
\end{document}